\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[skip=.55\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
  urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Samuel Korsky},
  pdftitle={Dense Integer Polynomials with Sparse Powers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\proofstep}[1]{\par\noindent\textit{#1.}\enspace\ignorespaces}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}
  {\LARGE\@title\par}\vspace{.6\baselineskip}
  {\large\@author\par}\vspace{.35\baselineskip}
  {\normalsize\@date\par}
\end{center}}
\makeatother
\title{Dense Integer Polynomials with Sparse Powers}
\author{Samuel Korsky}
\date{November 27, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\bigskip

\begin{abstract}
\noindent For every sufficiently large $d$, we construct a degree-$d$ integer polynomial with all $d+1$ coefficients nonzero whose square has at most $4\sqrt{2d}+O(d^{1/4})$ terms. For each fixed $m\ge2$, a single dense integer polynomial of degree $d$ can have $O_m(\sqrt d)$ terms in every power from $2$ through $m$. The same bound holds for $P(f)$ when $P$ is any prescribed integer polynomial of degree $m$ and the dense input $f$ may depend on $P$.
\end{abstract}

\section{Introduction}

How few terms can the square of a dense polynomial have? Write $t(g)$ for the number of nonzero coefficients of $g$. A degree-$d$ polynomial is \emph{dense} if all $d+1$ coefficients are nonzero. With positive coefficients its square has all $2d+1$ terms. With both signs, most of these terms can cancel.

R\'edei asked how small $t(g^2)$ can be for a given $t(g)$. In 1947 R\'enyi, reporting on joint work with Kalm\'ar and R\'edei, gave a dense polynomial with 29 terms whose square has 28~\cite{renyi}. A single example gives an infinite family: If $g$ is dense of degree $k-1$ and $t(g^2)=s$, then $\prod_{i=0}^{r-1}g(x^{k^i})$ has all $k^r$ terms, by uniqueness of base-$k$ digits. Its square has at most $s^r$ terms.

Erd\H{o}s obtained $O(n^{1-\delta})$ terms in the square for every input size $n$ and some $\delta>0$, allowing rational coefficients and gaps in the exponents~\cite{erdos}. For dense squares, Verdenius obtained the exponents $\log 6/\log 9\approx0.8155$ over the integers and approximately $0.8107$ over the reals~\cite{verdenius,cd}. Unsolved Lab reports an integer exponent of approximately $0.812807$~\cite{lab}. Our first construction improves the best known exponent to $0.5$ and works in every sufficiently large degree.

\begin{theorem}[Squares]\label{thm:square}
For every sufficiently large $d$ there is a dense $f\in\Z[x]$ of degree $d$ with $t(f^2)\le 4\sqrt{2d}+O(d^{1/4})$.
\end{theorem}

FrontierMath asks for a dense integer polynomial with $t(f^2)<\sqrt{\deg f}$~\cite{epoch}. Such an example would give an exponent strictly below $1/2$ along a sequence of degrees, since the base-$k$ construction above has exponent $\log s/\log k$.

\begin{theorem}[Several powers and prescribed compositions]\label{thm:general}
For each integer $m\ge2$ there are constants $C_m$ and $d_0(m)$ such that the following statements hold for every $d\ge d_0(m)$.
\begin{enumerate}
\item\label{item:powers} There is one dense $F\in\Z[x]$ of degree $d$ such that $t(F^j)\le C_m\sqrt d$ for every $2\le j\le m$.
\item\label{item:comp} For each $P\in\Z[t]$ of degree $m$, there is a dense $f_P\in\Z[x]$ of degree $d$ such that $t(P(f_P))\le C_m\sqrt d$.
\end{enumerate}
\end{theorem}

Verdenius obtained the exponent $0.99934\ldots$ for dense real cubes~\cite{verdenius,cd}. Coppersmith and Davenport constructed, in each degree $d$, a single dense real $F$ with $t(F^j)=O_m(d^{1-\delta_m})$ for all $2\le j\le m$ and some $\delta_m>0$. They also treated compositions over $\mathbb C$~\cite{cd}. If $P'(a)=0$, Taylor's formula expresses $P(a+F)$ as a constant plus a linear combination of $F^2,\ldots,F^m$. Over the integers a suitable constant $a$ need not exist. For example, the critical points of $P(t)=t^3+t$ are $\pm i/\sqrt3$. Part~\ref{item:comp} applies to this cubic as well.

Schinzel proved the R\'enyi--Erd\H{o}s conjecture that $t(f^2)$ tends to infinity with $t(f)$ over $\mathbb C$, and proved the same for each fixed power~\cite{schinzel87}. Schinzel and Zannier give the explicit bound $t(f^m)\ge 2+\log d/\log(4m)$ for dense $f$ of degree $d\ge1$~\cite[Theorem~1]{sz}. Schinzel also asked about compositions, including $P(t)=t^3-t$~\cite[p.~152]{schinzel95}. Zannier showed that if $P,f$ are nonconstant complex polynomials and $t(P(f))\le L$, then $t(f)\le B(L)$ for a bound independent of $P$~\cite[Theorem~1]{zannier}.

Section~\ref{sec:square} uses parity to sharpen the square bound. Section~\ref{sec:simultaneous} uses several periods to make the powers of a single polynomial sparse simultaneously. Periods of order $\sqrt d$ have $O_m(\sqrt d)$ multiples through $md$. Passing to an ordinary polynomial costs $O_m(\sqrt d)$ further terms. Section~\ref{sec:composition} handles the linear term in a composition.

\section{Squares}\label{sec:square}

Write $S_k(x)=1+x+\cdots+x^{k-1}$. Modulo $z^p-1$, each residue has $p$ representations as an ordered sum of two residues. Hence $S_p^2=pS_p$ and $(2S_p-p)^2=p^2$ in this ring. For $p=5$, the block of coefficients is $(-3,2,2,2,2)$ and its cyclic square is $(25,0,0,0,0)$. We repeat a block of this form and control the terms that appear when the repetitions end.

\begin{proof}[Proof of Theorem~\ref{thm:square}]
\proofstep{Separating the two parities} Given $G=\sum g_nx^n$, form $F=\sum(-1)^{\lfloor n/2\rfloor}g_nx^n$ by applying the repeating signs $+,+,-,-$. Writing $[x^n]$ for coefficient extraction gives
\begin{align*}
  [x^{2k}]F^2   &=(-1)^k[x^{2k}]G(x)G(-x),\\
  [x^{2k+1}]F^2 &=(-1)^k[x^{2k+1}]G(x)^2 .
\end{align*}
For indices summing to $2k+1$ the two signs multiply to $(-1)^k$. For indices summing to $2k$ their product is $(-1)^k$ on even pairs and $-(-1)^k$ on odd pairs. Thus we can count even degrees in the reflected product and odd degrees in the ordinary square.

\proofstep{Building the polynomial} For odd $k$, set $A_k=(1+x)S_k$. The geometric-sum formula gives $A_k(x)A_k(-x)=1-x^{2k}$. Choose odd $p>4$, odd $q\ge1$, and $2\le r\le pq$. Put $B=A_q(x^p)$, so that
\[
  B(x)B(-x)=1-x^{2pq},\qquad A_pB=(1+x)(1+x^p)S_{pq}.
\]
We use $G=B(C-M)$, where $C=A_p^2R$, $R=r-1+x^r$, and $M$ is a monomial. The identity $G^2-(BM)^2=B^2C(C-2M)$ explains the choice of $M$. The factor $B^2C$ contains $S_{pq}^2$, so a double zero of $C-2M$ at $1$ will turn $S_{pq}^2$ into $(1-x^{pq})^2$. Now $R'(1)=R(1)=r$, and symmetry gives $A_p'(1)/A_p(1)=p/2$. Thus $C(1)=4p^2r$ and $C'(1)=(p+1)C(1)$. Taking $M=2p^2r\,x^{p+1}$ makes $2M$ agree with $C$ in both value and first derivative at $1$.

To check density, write $BC=S_{pq}(1+x)(1+x^p)A_pR$. Before multiplication by $R$ the positive coefficients fill $[0,pq+2p]$. The shift by $r\le pq$ extends this interval through $d=p(q+2)+r$. Each coefficient of $BC$ is at most $8pr$, the sum of the coefficients of $(1+x)(1+x^p)A_pR$. Every nonzero coefficient of $BM$ is at least $2p^2r>8pr$. Subtraction therefore leaves every coefficient nonzero. In the interior $2p+r+1\le n<pq$, $BC$ contributes $8pr$ everywhere and $BM$ subtracts $4p^2r$ once per period. Up to a shift and a factor $4pr$, this is the block $2S_p-p$.

\proofstep{Counting terms} Since $M(-x)=M(x)$, the reflected product is
\[
 (1-x^{2pq})\bigl(C(x)C(-x)-M(C(x)+C(-x))+M^2\bigr).
\]
Here $C(x)C(-x)=(1-x^{2p})^2R(x)R(-x)$ has $O(1)$ terms. Only the even degrees of $C$ occur in $C(x)+C(-x)$, at most $p+\lfloor r/2\rfloor+1$ terms. The two shifts from $1-x^{2pq}$ give at most $2p+r+O(1)$ even terms in $F^2$.

For odd degrees, $(BM)^2$ contributes at most $q$ terms, one for each odd $i$ between $0$ and $2q$ at exponent $2(p+1)+ip$. The remaining contribution is
\[
  G^2-(BM)^2=(1-x^{pq})^2H,\qquad
  H=(1+x)^2(1+x^p)^2R\cdot\frac{C-2M}{(1-x)^2}.
\]
The double zero makes $H$ a polynomial of degree $4p+2r$. Each of its three shifts contains at most $2p+r+1$ odd exponents. Together the two counts give $t(F^2)\le q+8p+4r+O(1)$.

\proofstep{Hitting the prescribed degree} The cost $q+8p$ suggests $p\approx\sqrt{d/8}$ and $q\approx8p$. Let $s$ be the least odd integer at least $\sqrt{d/8}$. Set $p=s-2t$, $q=8(s+2t)-1$. As $t$ increases, the cost stays at $16s-1$, while
\[
 p(q+2)=8s^2+s-32t^2-2t .
\]
Take the first integer $t\ge0$ with $p(q+2)\le d-2$. The initial excess over $d-2$ is positive and $O(\sqrt d)$, so $t=O(d^{1/4})$. The last step decreases the product by $64t-30$. Thus $r=d-p(q+2)$ is at least $2$ and is $O(d^{1/4})$. For large $d$, both $p$ and $q$ are of order $\sqrt d$ and $r\le pq$. The resulting $F$ has degree $d$ and $t(F^2)\le 16s+O(d^{1/4})=4\sqrt{2d}+O(d^{1/4})$.
\end{proof}

\section{Several powers at once}\label{sec:simultaneous}

Start with the square and cube. Let $\nu=e^{\pi i/3}$ and take the four weights $1,i,\nu,i\nu$. Their sum is $W=(1+i)(1+\nu)\ne0$. Their squares sum to zero because $i^2=-1$, and their cubes sum to zero because $\nu^3=-1$.

Give each weight $w_i$ its own period $p_i$, with the periods pairwise coprime. Write $\mu_p$ for the set of $p$th roots of unity. Assign $w_i$ to each root in $\mu_{p_i}\setminus\{1\}$. This gives four disjoint sets, and the geometric-sum formula gives
\begin{equation}\label{eq:grid}
 \sum_{\xi\in\mu_{p_i}\setminus\{1\}}\xi^n=p_i{\bf1}_{p_i\mid n}-1.
\end{equation}
For example, take the periods $5,7,11,13$ in that order. At $n=1$ each set contributes $-1$ times its weight, so the combined sums with weights $w_i$, $w_i^2$ and $w_i^3$ are $-W,0,0$. At $n=5$ only the first set changes, and its weight is $1$, so the sums are $5-W,5,5$. Thus the first sum can be nonzero at every index while the other two vanish away from multiples of the periods.

For one weighted root $\alpha$, the polynomial $c_\alpha S_\ell(\alpha x)$ has coefficient $c_\alpha\alpha^n$ at degree $0\le n<\ell$. Its $j$th power contributes $c_\alpha^j\alpha^n[x^n]S_\ell(x)^j$ at degree $n$. All roots share the factor $[x^n]S_\ell^j$, so the sum of these contributions has the desired cancellations. The power of a sum also contains mixed products between distinct roots. The next lemma confines their effect to a few short intervals by changing coefficients at the two ends.

\begin{samepage}
\begin{lemma}\label{lem:lift}
Let $T$ be a set of $r\ge1$ distinct nonzero algebraic numbers, with a nonzero algebraic weight $c_\alpha$ for each $\alpha\in T$. Suppose every automorphism of $\overline{\Q}$ over $\Q$ permutes the pairs $(\alpha,c_\alpha)$. Write $v_j(n)=\sum_{\alpha\in T}c_\alpha^j\alpha^n$. Fix $m\ge2$, set $H=2(m-1)r$, and suppose $d>2H$. With $\ell=d-H$, there is a polynomial $f\in\Q[x]$ of degree $d$ satisfying $[x^n]f=v_1(n)$ for $H<n<\ell$ and having nonzero coefficients on $[0,H]$ and $[\ell,d]$. For $2\le j\le m$,
\begin{equation}\label{eq:outside}
 [x^n]f^j=v_j(n)\,[x^n]S_\ell(x)^j
 \qquad\text{for }n\notin I_j,\qquad I_j=\bigcup_{k=0}^j[k\ell,k\ell+jH].
\end{equation}
In particular, at most $(j+1)(jH+1)$ indices are exceptional.
\end{lemma}
\end{samepage}

\begin{proof}
\proofstep{Truncate a geometric series} For $h=0,\ell$, put
\[
 A_h(x)=\sum_{\alpha\in T}\frac{c_\alpha\alpha^h}{1-\alpha x}.
\]
The coefficients of $A_0$ are $v_1(0),v_1(1),\ldots$. Subtracting $x^\ell A_\ell$ removes the tail starting at degree $\ell$. Before taking this difference, we correct each $A_h$ by a polynomial $P_h$.

\proofstep{Cancel the unwanted terms at each pole} Near $x=\alpha^{-1}$, use $t=1-\alpha x$. One summand of $A_h$ has a pole $C/t$, where $C=c_\alpha\alpha^h$. The others give a Taylor series $a_0+a_1t+\cdots$. On squaring, $a_0$ produces the extra pole $2Ca_0/t$. To handle all powers through $m$, choose $P_h$ to cancel $a_0,\ldots,a_{m-2}$ at every pole. Then $B_h=A_h+P_h$ satisfies
\begin{equation}\label{eq:jet}
 B_h=\frac{c_\alpha\alpha^h}{1-\alpha x}+O\big((1-\alpha x)^{m-1}\big)
 \qquad (x\longrightarrow\alpha^{-1}).
\end{equation}
This prescribes $P_h$ modulo $(1-\alpha x)^{m-1}$ at each $\alpha$. The moduli are pairwise coprime, so the polynomial Chinese remainder theorem gives a unique solution of degree less than $M=(m-1)r$, the degree of their product $D(x)$. The conditions are permuted by conjugation, so uniqueness gives $P_h\in\Q[x]$.

\proofstep{Fill the two ends} We may add any multiple of $D$ to either interpolant. Choose one multiple $U$ of degree $H=2M$ with every coefficient nonzero. To do this, take $U(x)=D(x)S_{M+1}(tx)$. At each degree $u\le M$ its coefficient contains the term $D(0)t^u$, and at $M<u\le2M$ it contains the leading coefficient of $D$ times $t^{u-M}$. Each is a nonzero polynomial in $t$, so one integer $t$ works for all of them. Now set
\begin{equation}\label{eq:ends}
 f=B_0-x^\ell B_\ell=\sum_{n=0}^{\ell-1}v_1(n)x^n+P_0-x^\ell P_\ell .
\end{equation}
Adding $A U$ to both $P_0$ and $P_\ell$ changes just the two disjoint intervals $[0,H]$ and $[\ell,\ell+H]$. Each coefficient there excludes at most one scalar $A$. Choose an integer $A$ avoiding all these values. This also makes the coefficient at $\ell+H=d$ nonzero.

\proofstep{Count the exceptional indices} Expand $(B_0-x^\ell B_\ell)^j$. At the pole $\alpha^{-1}$, multiplying the pole terms in $B_0^{j-k}B_\ell^k$ gives $c_\alpha^j\alpha^{k\ell}/(1-\alpha x)^j$. Any product using an error term from~\eqref{eq:jet} has order at least $(m-1)-(j-1)=m-j\ge0$ there. Subtract this pole term for each $\alpha$. The remainder $E_{jk}$ has no finite poles and grows at most as $x^{jH}$ at infinity, so it is a polynomial of degree at most $jH$. Summing over $k$ now gives
\[
 f^j=\sum_{\alpha\in T}c_\alpha^j S_\ell(\alpha x)^j
       +\sum_{k=0}^j(-1)^k\binom jk x^{k\ell}E_{jk}(x).
\]
Indeed, for each $\alpha$ the binomial sum of its pole terms has numerator $(1-(\alpha x)^\ell)^j$ and denominator $(1-\alpha x)^j$. The second sum is supported in $I_j$. At degree $n$ the first sum contributes $[x^n]S_\ell(x)^j$ times $\sum_\alpha c_\alpha^j\alpha^n$, proving~\eqref{eq:outside}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}, part~\ref{item:powers}]
\proofstep{Choose weights and periods} For each $k=2,\ldots,m$, let $\nu_k=e^{\pi i/k}$. Take as weights $w_1,\ldots,w_s$ all $s=2^{m-1}$ products $\prod_{k\in S}\nu_k$ over subsets $S\subseteq\{2,\ldots,m\}$, including the empty product and retaining repetitions. Expanding the products below gives
\begin{equation}\label{eq:weights}
 W=\sum_i w_i=\prod_{k=2}^m(1+\nu_k)\ne0,\qquad
 \sum_i w_i^j=\prod_{k=2}^m(1+\nu_k^j)=0\quad(2\le j\le m).
\end{equation}
The vanishing factor is the one with $k=j$. For the periods, fix the first $s$ primes $q_i$ and take $p_i$ to be the least power of $q_i$ exceeding $\sqrt d$. Then $\sqrt d<p_i\le q_i\sqrt d$, and the $p_i$ are pairwise coprime.

\proofstep{Make the coefficients rational} Let $K$ be any number field containing $\nu_2,\ldots,\nu_m$, and let $e=[K:\Q]$. Take one copy of the roots for each embedding $\sigma:K\hookrightarrow\mathbb C$. To separate these copies, choose a primitive element $\theta$ of $K$ over $\Q$ and set $\lambda=1+\eta\theta$ for a small positive rational $\eta$. Use the points $\sigma(\lambda)\xi$ in copy $\sigma$. Two different roots $\xi$ give different limits as $\eta\to0$. For the same root and distinct embeddings, the linear terms in $\eta$ differ because the conjugates of $\theta$ are distinct. There are finitely many pairs, so a single $\eta$ makes all points distinct and $\lambda\ne0$.

Give each point $\sigma(\lambda)\xi$ with $\xi\in\mu_{p_i}\setminus\{1\}$ weight $\sigma(\gamma w_i)$ for a common $\gamma\in K$. Conjugation permutes the pairs. By~\eqref{eq:grid} their weighted sum is
\begin{equation}\label{eq:trace}
 v_j(n)=\Tr_{K/\Q}\!\left(\gamma^j\lambda^n
            \left(\sum_{i:p_i\mid n}p_iw_i^j-\sum_i w_i^j\right)\right),
\end{equation}
where the trace sums over the $e$ embeddings. For $1\le n\le d$ at most one $p_i$ divides $n$, since any two have product greater than $d$. At $j=1$ the expression in parentheses is either $-W$ or $p_iw_i-W$. Both are nonzero for large $d$, since $|w_i|=1$ and $p_i>s\ge|W|$. Thus $v_1(n)=\Tr(\gamma z_n)$ with $z_n\ne0$. This linear form is nonzero, as its value at $z_n^{-1}$ is $e$. Taking $\gamma=1+t\theta+\cdots+t^{e-1}\theta^{e-1}$ turns each form into a nonzero polynomial in $t$ because $1,\theta,\ldots,\theta^{e-1}$ span $K$. One integer $t$ avoids their finitely many roots.

\proofstep{Count the surviving terms} For $2\le j\le m$, the last sum in~\eqref{eq:trace} vanishes by~\eqref{eq:weights}. Thus $v_j(n)=0$ unless some $p_i$ divides $n$. There are $r=e\sum_i(p_i-1)=O_{m,e}(\sqrt d)$ roots, so $H=2(m-1)r=O_{m,e}(\sqrt d)$ and $d>2H$ for large $d$. Lemma~\ref{lem:lift} gives a dense $f$ of degree $d$ and
\begin{equation}\label{eq:count}
 t(f^j)\le (j+1)(jH+1)+\sum_{i=1}^s\bigl(1+\lfloor jd/p_i\rfloor\bigr)=O_{m,e}(\sqrt d).
\end{equation}
The first term counts the exceptional intervals and the sum counts multiples of the periods. Taking $K=\Q(\nu_2,\ldots,\nu_m)$ makes $e$ depend only on $m$. Multiplying $f$ by a common denominator gives the desired $F\in\Z[x]$.
\end{proof}

\section{Prescribed compositions}\label{sec:composition}

Even when $F^2,\ldots,F^m$ are sparse, the linear term of $P(F)$ can contribute $d+1$ terms. For $P(t)=t^3+t$, shifting by $c$ changes that term to $(3c^2+1)F$. We seek a short $J$ for which $JF$ is sparse, then choose $c$ so that $J\mid 3c^2+1$. For general $P$ we need $J\mid P'(c)$.

\begin{proof}[Proof of Theorem~\ref{thm:general}, part~\ref{item:comp}]
\proofstep{Find a short multiplier} Adjoin one root $a$ of $P'$ to the field $K$ in Section~\ref{sec:simultaneous} before constructing $F$. This increases $e=[K:\Q]$ by a factor of at most $m-1$, so~\eqref{eq:count} still gives $O_m(\sqrt d)$ terms in every power from $2$ to $m$. Put
\[
 J(x)=\prod_{\sigma:K\hookrightarrow\mathbb C}(1-\sigma(\lambda)x)\in\Q[x].
\]

To bound $t(JF)$, use~\eqref{eq:ends} before clearing denominators. The endpoint corrections have $O_m(\sqrt d)$ terms. In~\eqref{eq:trace}, the sum over $i$ with $p_i\mid n$ likewise contributes only $O_m(\sqrt d)$ positions to the truncation. Multiplication by $J$ increases these counts by at most a factor of $e+1$. The remaining part is
\[
 -\sum_\sigma\sigma(\gamma W)S_\ell(\sigma(\lambda)x).
\]
In each geometric sum $J$ cancels the denominator, leaving $1-(\sigma(\lambda)x)^\ell$ times a polynomial of degree $e-1$. This gives at most $2e$ terms per summand, so $t(JF)=O_m(\sqrt d)$.

\proofstep{Choose the shift} The $e$ conjugates $\sigma(\lambda)$ are distinct and nonzero. Interpolate $c(x)$ of degree at most $e$ with $c(0)=0$ and $c(1/\sigma(\lambda))=\sigma(a)$ for each $\sigma$. The data are permuted by conjugation, so $c\in\Q[x]$. At each root of $J$, $c$ takes a root of $P'$. Since the roots of $J$ are simple, $J\mid P'(c)$.

Choose an integer $A$ for which $g=c+AF$ is dense of degree $d$. Each coefficient excludes at most one $A$, since $F$ is dense and $\deg c\le e<d$ for large $d$. Taylor expansion gives
\[
 P(g)=P(c)+A\cdot\frac{P'(c)}{J}\cdot(JF)+\sum_{j=2}^m\frac{A^j}{j!}\cdot P^{(j)}(c)\,F^j .
\]
Each multiplier and $P(c)$ has degree at most $me$. Thus each product uses only $O_m(1)$ shifts of a polynomial with $O_m(\sqrt d)$ terms. Finally $g(0)=AF(0)$ is an integer. If $N$ is a positive common denominator of the coefficients of $g$, then $f_P(x)=g(Nx)$ is a dense integer polynomial. The identity $P(f_P(x))=(P\circ g)(Nx)$ preserves every nonzero exponent of the composition. Both the constant and the degree threshold depend only on $m$.
\end{proof}

\paragraph{Open questions.}
\begin{enumerate}
\item Can a dense integer polynomial $f$ satisfy $t(f^2)<\sqrt{\deg f}$?
\item Do there exist an integer $m\ge3$ and a constant $c>0$ such that every dense integer polynomial $f$ of sufficiently large degree $d$ satisfies $\max_{2\le j\le m}t(f^j)\ge d^c$?
\end{enumerate}

\end{document}